\documentclass[10pt,a4paper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amssymb,mathtools,booktabs,microtype}
\usepackage[a4paper,margin=26mm,headheight=14pt]{geometry}
\usepackage{lmodern,tabularx,tikz}
\definecolor{ink}{HTML}{204571}
\definecolor{pine}{HTML}{00796F}
\definecolor{clay}{HTML}{B14B21}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdfauthor={Eren Ercan}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newcommand{\C}{\mathbb C}

\DeclareMathOperator{\Sym}{Sym}

\allowdisplaybreaks
\title[Diagonal moments at resonant weights]{Characters of diagonal coinvariants at resonant weights}
\author{Eren Ercan}
\date{29 December 2026}
\subjclass[2020]{13A50, 05E10, 05E05}
\DeclareMathOperator{\rowchar}{ch}
\keywords{Diagonal coinvariants, superspace, Schur functions, zero-sum partitions, weighted power sums}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Characters of diagonal coinvariants at resonant weights}}
\begin{document}
\begin{abstract}
With at least one commuting row, a nonempty vanishing subsum of the column weights makes the ring of diagonal coinvariants infinite-dimensional. We describe its entire character by finite characters on zero-sum blocks and symmetric algebras on their positions. The finite terms are Euler characteristics of explicit complexes supported at the origin. They give a simultaneous comparison of any two lists of weights in all row shapes and a formula near every face on which the first several parts grow. We include arbitrary independent exterior moments. For common moments the same finite calculation works for every number of commuting and exterior alphabets.
\end{abstract}
\maketitle
\setlength{\abovedisplayskip}{5pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{5pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{1pt plus 2pt}
\setlength{\belowdisplayshortskip}{4pt plus 2pt}
\setlength{\textfloatsep}{11pt plus 2pt minus 2pt}
\setlength{\intextsep}{10pt plus 2pt minus 2pt}

\tableofcontents
\begin{center}\small\renewcommand{\arraystretch}{1.2}
\begin{tabularx}{\linewidth}{@{}lXr@{}}\toprule
Setting & Conclusion & Result\\ \midrule
All weights & The character from finite complexes and free positions & \ref{main}\\
Distinct locations & Separation of the moments in the local ring & \ref{sep}\\
Large row shapes & A positive formula and the number of unbounded parts & \ref{tail}\\
Two systems & A finite equality test for every row shape & \S\ref{compare}\\
\bottomrule
\end{tabularx}
\end{center}
\section{The formula}
Let $V$ be the space of ordinary letters, $G$ a group of permutations of $n$ labels, and $\theta_{ui}$ exterior letters, $1\le u\le r$. Use the polynomial algebra on $n$ copies of $V$, tensored with the exterior algebra on the indicated letters. Write $X_i$ for the $i$th column. For each $I\subseteq[r]$ choose a list $w_{I,i}$ preserved by $G$, possibly zero. Put $c_i=w_{\varnothing,i}$. Divide by
\begin{equation}\label{mom}
 \sum_i w_{I,i}\theta_{I,i}f(X_i),\qquad
 \theta_{I,i}=\prod_{u\in I}^{\nearrow}\theta_{ui}.
\end{equation}
Here $f$ ranges over all monomials, including $1$ except when $I$ is empty. Denote the quotient by $Q$. The weights on a fixed exterior subset are independent of the ordinary multiplier. Write $X$ for the character alphabet of $V$ and keep every exterior degree.

Adjoin a label $0$, fixed by $G$, with $X_0=0$, $c_0=-\sum_{i=1}^n c_i$ and no exterior variables. Then the ordinary relations allow the constant term as well. A partition of the augmented set $E$ is allowed if every block has total weight zero. Order these partitions by refinement, with one block at the bottom. For any nonempty zero-sum set $B\subseteq E$ use the same convention on $B$. If it contains $0$ keep that column at zero. Otherwise take the ordinary columns modulo translation by placing their mean at zero. Let $Q_B$ denote the resulting quotient with just the relations of $B$. Thus $Q_E=Q$.

For a partition $\pi$ of $B$ let $M_{B,\pi}$ be the quotient in these same centred variables with the moments imposed separately on each block of $\pi$. For the bottom partition this is $Q_B$. Every refinement gives a quotient map. Define
\[
 C_B^j=\bigoplus_{\hat0=\pi_0<\cdots<\pi_j}M_{B,\pi_j}\qquad(j\ge0).
\]
The differential evaluated on a chain omits one of its entries other than the bottom and sums with alternating signs, starting with plus. Omitting the last uses the quotient map. Thus $C_B^0=Q_B$. Write
\[
 L_B=\sum_j(-1)^j[H^j(C_B)].
\]
All terms carry the natural action of permutations preserving the data of $B$. Write $W_\pi=\C^\pi/\C\mathbf1$ for block positions modulo a common translation. When a root is present this is the space with the root position fixed at zero, up to the canonical choice of representatives. The permutation representation on coordinate functions is self-dual.

\begin{theorem}\label{main}
Every $H^j(C_B)$ is finite-dimensional. In the completed character ring,
\begin{equation}\label{expansion}
 [Q]=\sum_{[\pi]}
 \operatorname{Ind}_{G_\pi}^{G}
 \left(\Sym(V\otimes W_\pi)\otimes
       \bigotimes_{B\in\pi} L_B\right).
\end{equation}
The sum takes one allowed partition from each $G$-orbit and $G_\pi$ is its stabilizer. Use the action transporting the blocks, with the signs for exterior letters and for cohomological degrees. After forgetting $G$ the formula becomes
\[
 \rowchar Q=\sum_\pi \Omega[X]^{|\pi|-1}\prod_{B\in\pi}\rowchar L_B,\qquad
 \Omega[X]=\prod_{x\in X}(1-x)^{-1}.
\]
The finite characters can be computed once with $n$ ordinary rows. The formula then holds as an identity of symmetric functions. For $w_I=c$ for all $I$ one may instead make the calculation with ordinary rows only and use $p_i[X]\mapsto p_i[X]+(-1)^{i-1}p_i[U]$ for the exterior alphabet $U$.
\end{theorem}

For example take $c=(1,-1,2)$, so $c_0=-2$. The only proper splitting is, into $\{1,2\}$ and $\{0,3\}$. Without exterior letters both centred factors are constants. The answer is the character of one polynomial column plus the kernel of restriction to that column. The kernel has finite length. For a nonresonant list, meaning every nonempty subsum of the original list is nonzero, there is only the bottom partition.

For the geometry of the support with one exterior row, the local decomposition, associated primes and depth are given in \cite[Corollary 6.6 and Theorem 6.7]{H}. The separation argument below also handles independent coefficients on every exterior subset. The alternating sum over refinements recovers the character along intersections of the support components, where counting the separate components would count some classes more than once.

For the unit list the stable row description and the Koszul resolution are in \cite{V}. The quotient question for two exterior rows is due to D'Adderio, Iraci and Vanden Wyngaerd \cite{DIV}. The decorated parking-function formula of Bai, Gu, Lin, Qiu and Zhang \cite{Bai} concerns the operator. The nonresonant quotient calculation with two ordinary and two exterior rows is in \cite{ET}. Gonz\'alez and Manosalva \cite{GM} give explicit bases in bounded degree. Our earlier calculation \cite{Char} allows varying weights at every ordinary order in each fixed degree. Theorem H of \cite{ET} tests preservation of all dimensions under exterior reweighting when the ordinary weights are nonresonant. The matching complex of \cite{W} also allows the coefficients to depend on the ordinary monomial. Here constancy in \eqref{mom} permits separation by the ordinary support, including at resonance.

\section{Separation at distinct points}
The collapsed position of each block contributes a polynomial column. More precisely, translating within the blocks gives
\begin{equation}\label{prod}
 M_{B,\pi}\simeq\Sym(V\otimes W_\pi)\otimes
                       \bigotimes_{D\in\pi} Q_D .
\end{equation}
Indeed the relations are invariant under such translations by the binomial theorem and the constant moments. Use the block means for unrooted blocks. With no root the single constraint on the means is their size-weighted sum. This is a permutation-equivariant complement to the diagonal.

\begin{lemma}\label{sep}
At an ordinary closed point group equal columns together in a partition $\sigma$, including the root when present. The localization of $M_{B,\pi}$ is zero unless every nonempty intersection of a block of $\pi$ with a block of $\sigma$ has weight zero. When they all have weight zero the map to $M_{B,\pi\vee\sigma}$ is a local isomorphism, where $\vee$ takes the common refinement.
\end{lemma}
\begin{proof}
Choose a linear form $t$ separating the distinct column values at the point. Over the localized coefficient ring the polynomials
$\prod_{i\in D}(T-t(X_i))$ for the classes $D$ of $\sigma$ have pairwise invertible resultants. By the Chinese remainder theorem there is a polynomial in $T$ taking the value one on the columns in a specified class and zero on the others, as identities in the local ring. Multiply each test polynomial in \eqref{mom} by that polynomial in $t$. This gives all intersection moments. For the ordinary equations the constant term is legitimate since the original blocks have total weight zero. A nonzero intersection sum therefore gives a unit. Conversely the original moments are sums of the intersection moments.
\end{proof}

\begin{proof}[Proof of finiteness]
Off the origin $\sigma$ has at least two blocks, by centring. If some block has nonzero sum the lemma kills all terms. Otherwise keep the partitions $\pi$ for which $\pi\vee\sigma$ is allowed. They form a lower order ideal. A chain ending outside contributes zero. On this order ideal the map $r(\pi)=\pi\vee\sigma$ is increasing, satisfies $\pi\le r(\pi)$ and fixes its image, the refinements of $\sigma$. All maps to $r(\pi)$ are isomorphisms after localization.

Here are details of the contraction. Regard the complex as the augmented cochains of the nonbottom partitions, with coefficients at the last entry and augmentation $Q_B$. Restrict to the image of $r$ and extend cochains back by applying $r$ to the chain and identifying the last coefficients. A repeated entry contributes zero. This composite is homotopic to the identity by the usual prism on the two order maps. On a chain $x_0<\cdots<x_p$ use the alternating sum of
\[
 x_0,\ldots,x_i,r(x_i),\ldots,r(x_p)\qquad(0\le i\le p)
\]
with the inverse last coefficient identification. In the coboundary all interior omissions cancel in pairs, leaving the two end maps. The augmentation commutes with both. In the image the least element is $\sigma$, with coefficient isomorphic to $Q_B$ by the lemma. Inserting $\sigma$ first, with zero on repetitions, contracts the augmented complex. Thus all homology is supported at the origin. The terms are finite modules over the ordinary polynomial ring, so each homology has finite length.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.93,font=\small]
\draw[->,ink] (-2.4,0)--(2.45,0) node[below] {$a$};
\draw[->,ink] (0,-1.95)--(0,2.1) node[left] {$c$};
\draw[line width=1.8pt,pine] (-2.05,0)--(2.05,0);
\draw[line width=1.8pt,clay] (0,-1.7)--(0,1.7);
\fill[ink] (0,0) circle (3pt);
\node[pine] at (1.52,-.48){$12\mid03$};
\node[clay] at (-1.14,1.2){$01\mid23$};
\node[anchor=west,align=left] at (3.1,1.22){$c_0=-1,\quad(c_1,c_2,c_3)=(1,-1,1)$\\[5pt]$X_1=a,\quad X_2=a+c,\quad X_3=c$};
\node[anchor=west,align=left] at (3.1,-.55){$\C[a,c]/(ac)\longrightarrow\C[a]\oplus\C[c]$\\[6pt]$\hspace{1.4cm} f\longmapsto(f(a,0),f(0,c))$\\[6pt]$\mathrm{Hilb}(Q)=2/(1-t)-1$};
\end{tikzpicture}
\caption{One ordinary row and two maximal splittings. The quadratic moment gives $-2ac$ and every higher moment lies in $(ac)$. The restriction is injective and the two constant terms must agree. The cokernel gives the negative term in $L_E$, with the sign action when the two branches are exchanged.}
\end{figure}

\subsection{Inversion with label symmetries}
\begin{proof}[Proof of \eqref{expansion}]
Take the trace of a permutation $g$ on each homogeneous component. A chain fixed by $g$ consists of fixed partitions, since the chain is ordered. Thus in $L_B$ the trace coefficient of a fixed partition $\rho$ is the M\"obius number from the bottom to $\rho$ in the poset of fixed partitions, by the alternating chain formula.

In the proposed answer first sum over the $g$-stable partitions $\pi$. For a cycle of $s$ blocks in $\pi$ take the trace on one block of the return map $g^s$, raising all alphabet weights to their $s$th powers. On cochains a vector of homological degree $j$ contributes sign $(-1)^{sj}$ from the Euler characteristic and $(-1)^{(s-1)j}$ from the cycle, hence $(-1)^j$. Exterior degrees retain their separate permutation signs. Expand each such trace by the chain formula. This gives a fixed refinement $\rho$ of $\pi$. The fixed interval $[\pi,\rho]^g$ is the product of the fixed intervals for these return maps, so its M\"obius number is the product of the coefficients. Further, the free positions for $\pi$ and the new positions within its blocks together give the positions for $\rho$, by block averages. Thus the coefficient of the trace on $M_{E,\rho}$ is
\[
 \sum_{\pi\le\rho,\ g\pi=\pi}\mu_{[\pi,\rho]^g}(\pi,\rho)
 =\mathbf1_{\rho=\hat0}.
\]
This is \eqref{expansion} by \eqref{prod}.

All ordinary polynomial functors here are subquotients of sums of polynomial rings on at most $n$ columns, so their Schur functions have length at most $n$. Evaluation in $n$ letters detects every multiplicity and every ordinary degree. In the common case polarize into distinct ordinary letters before imposing the relations. Projecting the repeated slots onto the trivial representation for an even row and the sign for an odd row commutes with taking quotients by semisimplicity. It gives the indicated substitution on Schur functors. In a block containing the root there are no letters at the root. There are two equivalent ways to account for the odd means on an unrooted block. In \eqref{prod} only the ordinary variables are centred and the odd means remain in the block quotient. When polarizing the ordinary calculation, centre the odd variables as well and put their means in the position factor. Indeed expansion after an odd translation uses the moments on all smaller subsets with the same weights, including the zero constant ordinary moment. The two descriptions are related by an invertible linear change of variables. Thus the substitution applies to the whole formula once, including the positions.
\end{proof}

\section{The rows that can grow}
Let $d$ be one less than the maximum number of blocks. For each partition $\pi$ write
\[
 \bigotimes_{B\in\pi}L_B=\sum_\nu s_\nu[X]A_{\pi,\nu}.
\]
Let $b$ be the largest $|\nu|$ occurring anywhere in these finite sums. For a skew diagram $\lambda/\nu$ write $S_{\lambda/\nu}$ for its skew Schur functor and take it to be zero unless $\nu\subseteq\lambda$. Write $Q_\lambda$ for the ordinary row multiplicity, retaining the exterior degrees. 
\begin{theorem}\label{tail}
Every row multiplicity is
\begin{equation}\label{all}
 Q_\lambda=\sum_{[\pi],\nu}
 \operatorname{Ind}_{G_\pi}^G
 \big(S_{\lambda/\nu}W_\pi\otimes A_{\pi,\nu}\big).
\end{equation}
In particular $\lambda_{d+1}\le b$ for a nonzero multiplicity. Suppose $d>0$ and write $\lambda=(\alpha_1,\ldots,\alpha_d,\rho)$ with $\alpha_d>b$. Then
\begin{equation}\label{large}
 Q_\lambda=\sum_{\substack{[\pi],\nu\\|\pi|=d+1}}
 \operatorname{Ind}_{G_\pi}^G
 \big(S_\alpha W_\pi\otimes S_{\nu/\rho}W_\pi^*
                 \otimes A_{\pi,\nu}\big).
\end{equation}
All the $A_{\pi,\nu}$ in \eqref{large} are ordinary multiplicity spaces of tensor products of finite quotients. There are no subtractions. In degree zero in the exterior letters every $\alpha$ of length $d$ occurs, and hence $d$ is the precise number of parts that can grow together.
\end{theorem}
\begin{proof}
Cauchy's identity and Littlewood--Richardson give \eqref{all}. Every column of $\lambda/\nu$ has at most $|\pi|-1$ entries in a nonzero term. This proves both the bound on $\lambda_{d+1}$ and the restriction to maximum partitions. Their blocks admit no further splitting, so $L_B=[Q_B]$.

For a $d$-dimensional space $W$ one has, when $\alpha_d\ge\nu_1$ and $\rho_1\le\nu_1$,
\[
 S_{(\alpha,\rho)/\nu} W\simeq S_\alpha W\otimes S_{\nu/\rho}W^*.
\]
To see this, cut a semistandard tableau after column $l=\nu_1$. The right tableau has straight shape $\alpha-(l^d)$. A left column $j$ occupies rows $\nu'_j+1$ through $d+\rho'_j$. If $\rho\not\subseteq\nu$ there is no filling. Otherwise an entry in row $i\le d$ there is at most $i$, whereas a right entry in that row is at least $i$. Thus the cut imposes no further condition. In each left column put the missing letters, in increasing order from the bottom, into rows $\rho'_j+1$ through $\nu'_j$. Reverse the alphabet. This gives a tableau of $\nu/\rho$. Indeed for each threshold $t$ the heights $\nu'_j$ plus the counts of original entries at most $t$ are weakly decreasing in $j$. Subtracting $t$ gives the heights left over after the missing letters at most $t$ have been removed from below. This proves both directions of the tableau rule. The weight of the left part is the $l$th determinant power times the inverse weight of the missing letters, which proves the identity. If $\rho_1>l$ a column already has too many entries. The constant of each quotient gives the last assertion. One can also see it directly in \eqref{mom} by restricting to arbitrary block positions with all exterior letters zero. The latter restriction is onto the polynomial ring on $d$ columns and works for every $\alpha$ of length $d$.
\end{proof}

For common weights there is a useful reduction to the nonresonant problem. In each unrooted maximum block translate one column to zero, including its odd coordinates. Its odd position remains free. The weights on the other columns are nonresonant by minimality of the block. The same holds after deleting the root from its own block. This identifies the smaller characters needed for any symmetry fixing the chosen labels. For a permutation moving such a label use the centred description in \eqref{prod}.

For comparison, the two-ordinary-row problem in \cite[Theorems A and F]{ET} concerns the evaluation of these smaller nonresonant quotients by Theta operators. The distinction matters even for unit weights. The comparison there with the product of Theta operators uses the hook of leg $D-1$ at ordinary degree zero for exterior degree $D$ below the number of labels. The reported deficit for $r'\ge3$ positive exterior degrees is $\binom{r'-1}{2}$. Neither a Theta identity nor a hypothesis on such a deficit enters \eqref{large}. The finite reduction below computes the transverse characters directly.

For fixed ordinary dimension $a>0$ one also obtains the leading Hilbert coefficient. If $d>0$, the coefficient of $m^{ad-1}$ in the eventual dimension polynomial in ordinary degree $m$, keeping exterior degrees as a series, is
\[
 \frac{1}{(ad-1)!}\sum_{|\pi|=d+1}\prod_{B\in\pi}\operatorname{Hilb}(Q_B;1,U).
\]
Indeed each free position contributes $(1-t)^{-a}$ and all terms with fewer positions have a smaller pole. In a maximum block of size $s$ with just one even row and no odd rows the transverse dimension is $(s-1)!$, by the regular sequence of the first $s-1$ nonresonant moments.

For two even rows and common weights this specializes to
\[
 [m^{2d-1}]\dim Q_m=\frac{1}{(2d-1)!}
       \sum_{|\pi|=d+1}\prod_{B\in\pi}|B|^{|B|-2}
\]
without exterior rows. A singleton contributes one. Indeed by
\cite[Theorem A]{ET} the transverse quotient on $s-1$ labels has the ordinary planar character. Its dimension counts parking functions of length $s-1$, by the parking-function formula there. Of the $s^{s-1}$ preferences for circular parking, rotation leaves exactly one empty place at a specified position once per orbit, giving $s^{s-2}$.
The same argument keeps two exterior rows. Replace each power by the dimension series in the two exterior degrees of the quotient in \cite[Theorem A]{ET} on $s-1$ labels (one on zero labels), and multiply the product by $(1+u)^d(1+v)^d$ for the free odd positions. These coefficients depend only on the maximum partitions and their block sizes.

\section{Finite comparison for all alphabets}\label{compare}
For any two coefficient systems on the same labels and exterior rows, restrict to a common subgroup $G$. All character comparisons reduce to polynomial identities. For each $g\in G$ and stable $\pi$, multiply its trace contribution by
\[
 \prod_{x\in X}\det(1-xg\mid\C^n).
\]
The position factor cancels, since $W_\pi$ embeds in the permutation representation on the nonroot labels by fixing the root position. The result is a polynomial in $n$ ordinary letters and the exterior degree variables. Equality of the resulting sums for every $g$ is necessary and sufficient by Theorem \ref{main}. With common lists the same test with no odd rows decides simultaneous equality for every even and odd alphabet. This is a test of the two given lists. Constancy on the whole nonresonant set in every shape would require additional identities.

Here are finite instructions for obtaining the polynomials, including at special coefficients. In $n$ ordinary letters reduce each test exponent separately below the size of the block by the monic polynomial of the column values in that letter. For the ordinary equations use the augmented block so the constant relation is available. For a centred block without a root its zero sum gives the same relation. Compute the quotient modules in a free polynomial module indexed by exterior monomials, using all exterior multiples of each relation. Centring and block moments give presentations by these same operations. Compute kernels modulo images of the chain matrices by polynomial syzygies. Each resulting module has finite length by Theorem \ref{main}, so its standard monomials form a finite list. Reduce the permutation maps on these monomials and read the Schur characters by multiplying by the Vandermonde. This also computes $b$.

At fixed $n,r$ the test works uniformly in the coefficients on a finite constructible stratification. First fix all vanishing subsums and the group action by linear tests. On each irreducible parameter closure perform these module computations over its function field. Invert the finitely many leading coefficients and denominators used in the bases, the syzygy computations, the reductions of the defining relations in both directions and the zero remainders of the critical pairs. Equivalently compute each kernel by elimination on the graph of its presenting map. These identities then specialize to the same bases on that open part. Repeat on the remaining closed sets by Noetherian induction. This gives a uniform finite bound on $b$ and distinguishes coincidences of entire characters across different resonance patterns.

\newpage
\subsection*{A question}
For common nonresonant weights, is the full character always the restriction of the unit-weight character to the stabilizer of the weights, for every number of ordinary and exterior rows? By Theorem~\ref{main} it suffices at each $n$ to treat $n$ ordinary rows and no exterior rows.

\section*{Acknowledgment}
AI assistance contributed to the mathematical analysis, drafting and revision of this paper.

\email{eren321@gmail.com}

\begin{thebibliography}{99}
\bibitem{H} E. Ercan, \emph{Haiman's vanishing conjecture, Schur positivity across ranks for Delta operators, and diagonal harmonics in superspace}, \href{https://doi.org/10.5281/zenodo.25652837}{Zenodo} (2026).
\bibitem{Bai} H. Bai, F. Gu, Z. Lin, D. Qiu and M. Zhang, \emph{A proof of the Theta conjecture}, arXiv:2611.12451.
\bibitem{DIV} M. D'Adderio, A. Iraci and A. Vanden Wyngaerd, \emph{Theta operators, refined Delta conjectures, and coinvariants}, arXiv:1906.02623.
\bibitem{V} E. Ercan, \emph{Multivariate diagonal harmonics: character polynomials and proofs of two conjectures of Bergeron}, arXiv:2611.00629v2.
\bibitem{ET} E. Ercan, \emph{The Theta coinvariant conjecture and Vandermonde generation in superspace}, \href{https://doi.org/10.5281/zenodo.25711208}{Zenodo} (2026).
\bibitem{GM} C. Gonz\'alez and E. Manosalva, \emph{Explicit bases for diagonal coinvariants in bounded degree}, arXiv:2612.36169.
\bibitem{Char} E. Ercan, \emph{Counterexamples to the higher trivariate diagonal harmonics conjecture and characters in all degrees}, companion manuscript, 2026.
\bibitem{W} E. Ercan, \emph{Which weights preserve diagonal coinvariants in superspace?}, companion manuscript, 2026.
\end{thebibliography}
\end{document}